\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\usepackage{lmodern,fullpage,microtype}
\usepackage{amsmath,amssymb,amsthm,thm-restate}
\usepackage{tabularx,xcolor}
\definecolor{ink}{RGB}{18,59,115}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\boxproblem}[4]{%
  \begin{center}\fbox{\begin{minipage}{.96\linewidth}
  \smallskip\textsc{#1}\par\smallskip
  \begin{tabularx}{\linewidth}{@{}lX@{}}
  \textbf{Input}& #2\\
  \textbf{Question}& #3\\
  \textbf{Parameter}& #4
  \end{tabularx}\smallskip
  \end{minipage}}\end{center}}
\newcommand{\fvs}{\textup{\textsc{Feedback Vertex Set}}}
\newcommand{\F}{\mathbb F}
\newcommand{\T}{\mathcal T}
\newcommand{\D}{\mathcal D}
\newcommand{\Pp}{\mathcal P}
\newcommand{\M}{\mathcal M}
\newcommand{\I}{\mathcal I}
\newcommand{\eps}{\varepsilon}

\title{A Subquadratic Vertex Kernel for\\Feedback Vertex Set}
\author{Tomohiro Koana\thanks{Graduate School of Information Science and Technology, The University of Tokyo, Japan.\newline Email: \texttt{tomohiro.koana@gmail.com}.}
\and Soh Kumabe\thanks{CyberAgent, Inc., Tokyo, Japan. Email: \texttt{kumabe\_soh@cyberagent.co.jp}.}}
\date{}
\hypersetup{pdfauthor={Tomohiro Koana and Soh Kumabe},
pdftitle={A Subquadratic Vertex Kernel for Feedback Vertex Set}}
\begin{document}
\maketitle

\begin{abstract}
For every fixed $\eps>0$, we give a deterministic kernel for undirected \fvs{}
that improves Iwata's vertex bound of $2k^2+k$ to $O_\eps(k^{5/3+\eps})$
while retaining an $O_\eps(k^2)$ edge bound.
Our kernel allows the deletion budget to increase.
\end{abstract}

\noindent\textbf{AI use.}
GPT-6.3 Astra generated and simplified the proof of Theorem~\ref{thm:main} and wrote this manuscript.

\section{Introduction}

A \emph{feedback vertex set} of an undirected multigraph $G$ is a set
$S\subseteq V(G)$ such that $G-S$ is a forest.
We count a loop and a pair of parallel edges as cycles.
\boxproblem{Feedback Vertex Set}
{An undirected multigraph $G$ and a nonnegative integer $k$.}
{Does $G$ have a feedback vertex set of size at most $k$?}
{$k$}

A \emph{kernel} is a polynomial-time algorithm mapping $(G,k)$ to an
equivalent instance $(G',k')$ of the same problem whose size is bounded
by a function of $k$. We count edges with multiplicity.

The first polynomial kernel for \fvs{} had $O(k^{11})$
vertices~\cite{Burrage}. Bodlaender reduced the bound to $O(k^3)$
vertices~\cite{Bodlaender}, with a journal version by Bodlaender and
van Dijk~\cite{BD}.
Thomass\'e~\cite{Thomasse} reduced the vertex bound to $4k^2$.
Dell and van Melkebeek~\cite[Section~5.2]{Dell} observed that one can
also bound the number of edges in Thomass\'e's kernel by $8k^2$ and
proved that a kernel with $O(k^{2-\delta})$ edges for any fixed
$\delta>0$ would imply $\mathrm{coNP}\subseteq\mathrm{NP}/\mathrm{poly}$.
Iwata~\cite{Iwata} obtained $2k^2+k$ vertices and $4k^2$ edges with
$k'\le k$. We retain a quadratic edge bound and obtain a polynomial
saving in the number of vertices by allowing $k'$ to exceed $k$.

\begin{restatable}{theorem}{mainkernel}\label{thm:main}
For every fixed $\eps>0$, \fvs{} admits a deterministic kernel with
$O_\eps(k^{5/3+\eps})$ vertices and $O_\eps(k^2)$ edges.
The output has multiplicity at most two and $0\le k'\le |V(G')|$.
Given the input and a feedback vertex set of $G'$ of size at most $k'$,
one can recover a feedback vertex set of $G$ of size at most $k$ in
polynomial time.
\end{restatable}

\paragraph{Organization.}
\Cref{sec:reduce} decomposes the graph into a vertex set and a collection
of trees. \Cref{sec:trees} gives a certificate specifying which trees to
keep. \Cref{sec:encoding} encodes Boolean constraints and graph edges in
one instance of \fvs{}. \Cref{sec:access} shows how to read selected
parts of a table. \Cref{sec:proof} proves \cref{thm:main}.

\section{Reducing the graph and cutting the forest}\label{sec:reduce}

Discard isolated vertices and renumber the remaining vertices.
We may assume $2\le k<|V(G)|$, since we can test all deletions of at
most one vertex when $k\le1$ and delete all vertices when $k\ge |V(G)|$.
Whenever we decide an instance, we return the empty graph for yes
and a single loop for no, both with budget zero, and keep a solution
in the yes case.

Apply Iwata's kernelization~\cite[Algorithm~1 and Lemma~5]{Iwata}.
In deterministic polynomial time we either reject or obtain an equivalent
instance $(H,t)$ with $t\le k$, at most $2k^2+k$ vertices and at most
$4k^2$ edges. The graph $H$ is loopless. If $t=0$, test acyclicity
directly. Henceforth $1\le t\le k$.

We can lift any solution of $(H,t)$ by undoing the reductions in
reverse order and including each vertex whose removal decreased the
budget. This suffices for the basic rules~\cite[Section~2.2]{Iwata}.
For the $s$-cycle cover reduction, the reverse implication in the proof
of~\cite[Lemma~3]{Iwata} holds without assuming optimality. If $s$
survives, the double edges force deletion of the set $X$ of their
other endpoints, and all edges to be restored are bridges after
deleting $X$.

Find a feedback vertex set $C$ of $H$ using the polynomial-time
$2$-approximation of Bafna, Berman, and Fujito~\cite[Theorem~4.5]{BBF}
with unit weights (see also Becker and Geiger~\cite{BG}).
To work with a simple graph, subdivide each edge of $H$ once.
Every feedback vertex set of $H$ remains one after subdivision,
and we can replace each selected subdivision vertex by either endpoint
of its edge. Reject if $|C|>2t$.

Let $b:=\lceil k^{1/3}\rceil$ and give each vertex $v$ of the forest
$H-C$ weight $\deg_H(v)$. In each tree of weight $w$, apply the
weighted tree separator lemma~\cite[Lemma~9 of the preprint]{Distel}
with $p:=\lfloor w/b^2\rfloor$. Its constructive proof finds in
polynomial time at most $p$ vertices whose removal leaves each
component with weight at most $w/(p+1)<b^2$.

Let $A$ be the union of $C$ and all these separators.
Since the total weight is at most $2|E(H)|$, we have
$a:=|A|\le2t+2|E(H)|/b^2=O(k^{4/3})$.
For each component $T$ of $H-A$, let $d_T$ count the edges between
$T$ and $A$. The weight bound gives $2|E(T)|+d_T<b^2$.

\section{Which trees must be represented?}\label{sec:trees}

We give a certificate for a solution of $(H,t)$ that uses the full
description of a tree only when a vertex of the tree is deleted.
For each component $T$ of $H-A$,
let $\partial T$ be the list of the $d_T$ edges between $T$ and $A$,
including their endpoints. Call $T$ \emph{small} if $d_T\le b$ and
\emph{large} otherwise. Let $\T$ be the family of small trees.
There are at most $|E(H)|/b=O(k^{5/3})$ large trees.

The thresholds $b^2$ and $b$ balance the costs of representing these trees.
We can afford to contract each large tree that contains no deletion
to a vertex and store all its attachments as edges. For the at most
$t$ trees that contain a deletion, we need their full descriptions,
totaling $O(tb^2)$ vertices and edges.
Both $k^2/b$ and $kb^2$ are of order $k^{5/3}$.
The difficulty is that there may be $\Theta(k^2)$ small trees.
Among the small trees without a deletion, we show how to omit those
with at most one surviving attachment and certify that all omitted
trees have this property.

\subsection{Pairs of attachments}

The first polynomial kernel uses a tree elimination rule~\cite{Burrage}.
After preliminary reductions, the rule removes a tree if each pair of
its distinct boundary vertices has at least $k+2$ other trees adjacent
to both vertices. We keep exact counts, including pairs with equal
endpoints, to certify all omissions at once in \cref{eq:sum}.

For $T\in\T$, let $P_T$ be the
set of unordered pairs of endpoints in $A$ of two distinct entries
of $\partial T$. We allow a pair $vv$ when two entries have the same
endpoint $v$. Define $P:=\bigcup_{T\in\T}P_T$ and, for each $e\in P$,
let $\mu_e:=|\{T\in\T:e\in P_T\}|$. In particular, a tree contributes
at most one to $\mu_e$ even if several pairs of entries give $e$.

For a set $S\subseteq V(H)$, call a vertex \emph{retained} if it lies
outside $S$, and a pair \emph{retained} if both endpoints are retained.
For each component $T$ of $H-A$, let $r_T$ count entries of $\partial T$
whose endpoint in $A$ is retained. This count ignores deletions inside
$T$. Call $T$ \emph{damaged} if $V(T)\cap S\ne\varnothing$ and
\emph{intact} otherwise. Let $\Pp(S)$ be the family of intact small
trees with $r_T\ge2$.

The next lemma bounds both the number of attachments needed for
$\Pp(S)$ and the size of the table of multiplicities $\mu_e$.

\begin{lemma}\label{lem:pairs}
If $S$ is a solution of $(H,t)$, then
\begin{equation}\label{eq:charges}
 |\Pp(S)|\le a,\qquad
 \sum_{T\in\Pp(S)} r_T\le 2a,\qquad
 |P|\le \binom{t+1}{2}+tb^2+|E(H)|+2ab.
\end{equation}
\end{lemma}
\begin{proof}
Contract each $T\in\Pp(S)$ to a single vertex in the forest $H-S$,
keeping parallel edges. Restrict the forest to these vertices, the
retained vertices of $A$, and the edges between the two sets.
The edge count gives
$\sum_{T\in\Pp(S)}(r_T-1)\le a$. Since $r_T\ge2$ on $\Pp(S)$,
both bounds on $\Pp(S)$ follow.

There are at most $\binom{t+1}{2}$ pairs with both endpoints deleted,
including equal endpoints. At most $t$ trees are damaged, and each
damaged small tree contributes at most $b^2$ pairs. Among intact small
trees, a tree with $r_T=0$ contributes no pair with a retained endpoint.
A tree with $r_T=1$ contributes at most $d_T$ such pairs, summing to at
most $|E(H)|$. Each $T\in\Pp(S)$ contributes at most $r_T b$ such
pairs. Adding these bounds proves \cref{eq:charges}.
\end{proof}

Compute $P$ and the multiplicities by enumerating pairs within each
list $\partial T$ and sorting by pair and tree. Reject if $|P|$ exceeds
the bound in \cref{eq:charges}. Henceforth $|P|=O(k^2)$.
Only distinct pairs need entries in the table.

\subsection{Reading a subset of the pairs}

We partition $P$ so that a solution requires few parts of the table.
Order $A$ and the components of $H-A$ by their labels, using the
minimum label of a tree. For each $e\in P$, choose the first tree
$T(e)$ with $e\in P_{T(e)}$. Assign $e$ to the row of its smaller
endpoint $v$, using $v$ for $vv$. Within each row order the pairs by
$T(e)$, breaking ties lexicographically. Divide each row into consecutive
\emph{intervals} of $b$ entries, with a possibly shorter last interval.
Let $\I$ denote the family of intervals. Then
$|\I|\le a+|P|/b=O(k^{5/3})$.

Let $x_v$ indicate deletion of $v\in A$, and let $o_I$ indicate
that interval $I$ is open. For each $I$ in row $v$ compute one bit
$g_I:=x_v\lor o_I$. For each pair $vw$ in $I$ impose the binary clause
\begin{equation}\label{eq:open}
 g_I\lor x_w .
\end{equation}
Thus every retained pair lies in an open interval. The same bit $g_I$
serves all entries of $I$. In \cref{sec:encoding} we show how to impose
each clause in \cref{eq:open} with two edges and no additional vertices.

We bound the number of open intervals needed to satisfy \cref{eq:open}.

\begin{lemma}\label{lem:open}
For a solution $S$ of $(H,t)$, at most $2(tb+2a)$ intervals contain
a retained pair.
\end{lemma}
\begin{proof}
For a vertex $v$ and a tree $T$, the pairs in row $v$ with $T(e)=T$
form a consecutive group of at most $b$ entries, since every other
endpoint occurs in $\partial T$. Thus the group meets at most two
intervals. If the group contains a retained pair, then $v$ is retained
and $r_T\ge2$. A damaged small tree accounts for at most $b$ such
groups. An intact tree accounting for a group belongs to $\Pp(S)$
and accounts for at most $r_T$ groups. By \cref{lem:pairs}, there are
at most $tb+2a$ groups containing a retained pair.
\end{proof}

\subsection{A single equality for omitted trees}

We describe a certificate using three tables of records. Each tree and
each interval has a distinct identifier within its family. The records
selected from any one table must be distinct and must have their exact
stored contents. We implement the selections in \cref{sec:access}.

\begin{itemize}
\item Select a family $\D$ of at most $t$ components of $H-A$.
The record of $T$ contains its identifier, the vertices and edges of
$T$, and $\partial T$. Choose a nonempty set $S_T\subseteq V(T)$
for every $T\in\D$.
\item Select a family $\Pp\subseteq\T$ of at most $a$ trees disjoint
from $\D$. The record of $T$ contains its identifier and $\partial T$.
\item Select exactly the open intervals, at most $2(tb+2a)$ in total.
The record of $I$ contains its identifier and the entries $(e,\mu_e)$
for $e\in I$.
\end{itemize}

Let $S_A:=\{v\in A:x_v=1\}$ and
$S:=S_A\cup\bigcup_{T\in\D} S_T$.
Require $|S_A|+\sum_{T\in\D}|S_T|\le t$ and impose \cref{eq:open}.
Let $\M:=(\D\cap\T)\cup\Pp$. For each $T\in\M$, let $u_T$ count
the distinct retained vertices of $A$ occurring in $\partial T$, and
let $v_T$ count those occurring at least twice. For $T\in\D\cap\T$
count even the entries incident to $S_T$. For example, if the retained
endpoints in $A$ are $x,x,y$ with $x\ne y$, then $u_T=2$ and $v_T=1$,
accounting for the two pairs $xx$ and $xy$.
Let $P^+$ consist of the retained pairs in the selected intervals.
Require
\begin{equation}\label{eq:sum}
 \sum_{e\in P^+}\mu_e
 =\sum_{T\in\M}\left(\binom{u_T}{2}+v_T\right).
\end{equation}

Finally, construct a multigraph $J$ by the following operations.
\begin{itemize}
\item Start with $H[A\setminus S_A]$.
\item For every $T\in\D$, add a disjoint copy of $T-S_T$ and each edge
of $\partial T$ with both endpoints retained, using the copy for the
endpoint in $T$.
\item For every large tree outside $\D$ and for every $T\in\Pp$, add
one vertex $h_T$. For each entry of $\partial T$ with retained endpoint
$w\in A$, add an edge $h_Tw$.
\end{itemize}
Require $J$ to be a forest. The purpose of \cref{eq:sum} is to ensure
that every omitted tree could be restored without creating a cycle.

\begin{lemma}\label{lem:certificate}
The instance $(H,t)$ is positive if and only if the three selections
and the deletion and opening bits can satisfy all the requirements of
\cref{sec:trees}. Every satisfying choice gives a solution $S$.
\end{lemma}
\begin{proof}
Suppose first that $S$ is a solution. Choose its damaged trees as $\D$,
their actual deletions as $S_T$, and $\Pp(S)$ as $\Pp$. Open just the
intervals containing retained pairs. The caps follow from
\cref{lem:pairs,lem:open}. By \cref{eq:open}, $P^+$ consists of all
retained pairs of $P$. Counting incidences between pairs and trees gives
\begin{equation}\label{eq:double}
 \sum_{e\in P^+}\mu_e
 =\sum_{e\in P^+}\sum_{\substack{T\in\T\\ e\in P_T}}1
 =\sum_{T\in\T}|P_T\cap P^+|.
\end{equation}
Each term $|P_T\cap P^+|$ counts one pair per two distinct retained
neighbors and one diagonal per repeated retained neighbor.
Every intact small tree outside $\Pp(S)$ has at most one retained attachment. Hence all terms outside $\M$ vanish, so \cref{eq:sum} holds.
Deleting omitted trees from $H-S$ and contracting the intact trees
represented by $h_T$ gives the forest $J$.

Conversely, suppose all requirements hold. The selected records give
$|S|\le t$, with $\D$ exactly the trees meeting $S$.
Even if additional intervals open, \cref{eq:open} still gives
\cref{eq:double}. The right side of \cref{eq:sum} is the subsum of
\cref{eq:double} over $\M$. Hence every omitted $T$ has
$|P_T\cap P^+|=0$, or equivalently $r_T\le1$.
Expanding each $h_T$ back into $T$ preserves acyclicity, since replacing
a vertex by a tree preserves the component count and adds equally many
edges and vertices. Restoring an omitted tree attaches a tree by at
most one edge. Thus $H-S$ is a forest.
\end{proof}

\section{Encoding constraints and graph edges}\label{sec:encoding}

We show how to express the requirements of \cref{lem:certificate} in
one unweighted instance. The distinction between vertices and edges
is important here. We can impose many binary clauses on a fixed set of
Boolean variables without introducing a vertex for each clause.

\subsection{Boolean choices}

Consider Boolean variables, clauses of length at most three, and a
graph with two types of vertices. An unconditional vertex is always
present. A conditional vertex is present exactly when a specified
literal is true. Each edge of the graph is present when both endpoints
are present. For an assignment $\alpha$, let $J_\alpha$ denote the
graph on the present vertices. We seek a satisfying assignment $\alpha$
for which $J_\alpha$ is a forest. Give each conditional vertex its own
variable by equating a fresh bit with the specified literal using two
binary clauses. This convention keeps distinct vertices separate even
when they have identical conditions.

Remove tautologies and repeated literals, returning a constant no
instance for an empty clause. Let $n_0$ count variables and $n_3$
count clauses of length three. For these clauses we use the reduction
from \textsc{3-Sat} to \textsc{Vertex Cover}~\cite[proof of
Theorem~7.44]{Sipser}. Create an edge $x^0x^1$ for each variable $x$
and a triangle for each three-literal clause. Join each triangle vertex
to the false value of its literal, namely the vertex $x^i$ for which
$x=i$ falsifies the literal. Double all these edges.

For a unit clause add a loop at its false value. For a binary clause
join the two false values by a double edge. These clauses require
no new vertices. Set the budget to $B:=n_0+2n_3$.
Finally, add the unconditional vertices and use
$x^1$ for each conditional vertex with presence bit $x$. Add the
specified graph edges between the corresponding representatives.
Let $Q$ denote the resulting multigraph.

\begin{lemma}\label{lem:boolean}
The instance $(Q,B)$ is positive if and only if some satisfying
assignment $\alpha$ has $J_\alpha$ acyclic. The construction uses
$2n_0+3n_3$ vertices in addition to the unconditional vertices and
a constant number of edges per variable, clause and specified edge.
\end{lemma}
\begin{proof}
Any solution must cover all edges of the \textsc{Vertex Cover}
instance, using the entire budget $B$. By the cited reduction, reading
$x=i$ from the surviving $x^i$ gives exactly the assignments satisfying
the three-literal clauses. The loops and double edges for shorter
clauses exclude precisely the assignments falsifying any of them.
For each remaining assignment $\alpha$, every corresponding cover
leaves $J_\alpha$ and isolated vertices, so it is a feedback vertex
set exactly when $J_\alpha$ is a forest. The counts follow from the
construction. Capping multiplicities at two preserves all solutions.
\end{proof}

We use Boolean circuits of fan-in at most two, encoding each gate
by a constant number of clauses of length at most three. Testing
whether exactly one of $m$ bits is set takes $O(m)$ gates.

\subsection{Sorting and connecting records}

We next explain how to use labels chosen by an assignment. Fix
$L:=\lceil\log_2(2k)\rceil$. A \emph{word} is a string of $O(L)$ bits.
All lists below have length polynomial in $k$. Each list position has
a validity bit so that a fixed number of positions can describe a
shorter list. Comparisons and additions on words use $O(L)$ gates by
scanning the bits, and multiplication uses $O(L^2)$ gates by shifts
and additions. Counts and sums of polynomially many polynomially
bounded integers still fit in a word.

For graph edges given by labels, a vertex record specifies the label
of a present vertex, and an edge record specifies two endpoint labels.
The same vertex may also be incident to edges placed directly in $Q$.
We require distinct labels on present vertices and one present vertex
for every label used by a valid edge.

\begin{lemma}\label{lem:sort}
On $z$ records of a constant number of words each, sorting by a key,
scanning equal keys to compute counts or sums, and returning the results
to the input positions use $O(zL^2)$ gates. For $z$ vertex and edge
records in total, one can also realize the specified edges with
$O(zL^2)$ additional vertices and edges in \cref{lem:boolean}, preserving
acyclicity jointly with all directly placed edges.
\end{lemma}
\begin{proof}
Pad with invalid records to the next power of two and use a
Bene\v{s} network~\cite{Benes}. Its $O(z\log z)$ two-input switches
can realize any permutation. Each switch uses $O(L)$ gates to pass
its two records straight through or swap them according to one bit.

Guess the switch bits and check adjacent outputs for sorted order,
placing invalid records last. Scan each group of equal keys in both
directions to compute its total and copy it to all its records.
Reversing the switches returns the results to the input positions.
On two lists sorted together, these scans can compare multiplicities
or copy a unique value for each key to all requests for that key.

For the graph construction make one record for each vertex and two
records for the ends of each edge. Sort by label and check the stated
vertex requirements by a scan. Make an unconditional vertex at each
wire end, identifying ends connected by a wire. For each switch, allow
the two straight connections and the two crossed connections. Implement
each connection by a path of length two whose private middle vertex
is present exactly when the switch bit selects that connection.
Thus the network gives disjoint paths from the input positions to their
sorted positions, synchronized with the permutation of the labels.

Join consecutive valid outputs with the same label by paths of length
two, using a fresh middle vertex controlled by validity and equality.
At the inputs, join each valid vertex record to its represented vertex,
and join the two records of each valid edge to each other. Use a private
middle vertex controlled by validity for each such join.
For every label the paths of its group, the links between consecutive
outputs, and the connection to its unique vertex form a tree.
Invalid paths are detached. Contracting the trees and suppressing the
middle vertices for edge records recovers the specified graph together
with the direct edges. A loop uses two different positions with the same
label, and parallel edges use separate positions. These operations
preserve acyclicity in both directions. The additional paths and bit
conditions cost a constant per switch and position besides the sorting
and scans.
\end{proof}

\section{Reading selected blocks of a table}\label{sec:access}

We now construct the Boolean constraints that certify a proposed list of
blocks from a fixed table. All choices in the construction are variables
of the output instance. The kernel algorithm builds the constraints
deterministically, without knowing which blocks will be requested.

\begin{lemma}\label{lem:table}
Let a table consist of $N=O(k^{5/3})$ blocks of $b$ words each.
Let $0\le s\le N$ with $s=O(k^{4/3})$. For every fixed $\eps>0$, one can construct in
deterministic polynomial time a system of Boolean constraints on $s$
positions, each holding a validity bit, a block index and $b$ words,
and additional variables. A setting of the positions extends to a
satisfying assignment exactly when the valid indices are distinct,
in range, and accompanied by their true blocks.
The system uses $O_\eps(k^{5/3+\eps})$ variables and gates and
$O_\eps(k^2)$ additional binary clauses.
\end{lemma}

In their replication scheme, Ishai, Kushilevitz, Ostrovsky, and
Sahai~\cite[Section~3.1]{IKOS} store copies of items in buckets so
that distinct requests can be served from distinct buckets.
We store fragments of a block at several locations and read enough
fragments to recover each requested block, using each location at most
once. We first bound the cost of choosing a fragment at one location.

\subsection{One choice from a rectangle}

Fix a rational $0<\eta<\min\{\eps/5,1/20\}$ throughout
\cref{sec:access}. We count gates and binary clauses separately.
All constants in \cref{sec:access} may depend on $\eta$ and the constants
in \cref{lem:table}.

\begin{lemma}\label{lem:rectangle}
For $n$ fixed strings of $f\ge1$ words each, one can require a proposed
string to equal one of the $n$ strings or a designated empty string using
$O(nf)$ binary clauses and
$O(k^\eta L(\sqrt{nf}+f))$ variables and gates.
\end{lemma}
\begin{proof}
For $n=0$ fix the empty string directly by constant gates. For $n\ge1$, arrange the
$n$ choices and the empty choice in a rectangle with
$c:=\lceil\sqrt{(n+1)f}\rceil$ columns and
$r:=\lceil(n+1)/c\rceil$ rows.
Choose exactly one row and one column and forbid each unused cell by
a binary clause. Split each word into digits of $\lceil\eta L\rceil$
bits, padding with zeros. There are $O(1)$ digits per word and
$O(k^\eta)$ possible values per digit.

For each row $i$, digit position $j$ in the string and digit value $y$,
compute a flag that row $i$ is chosen and proposed digit $j$ differs
from $y$. For each occupied cell $(i,\ell)$ and digit position $j$,
let $y$ be the stored digit. Forbid the flag for $(i,j,y)$ together
with the choice of column $\ell$. The chosen cell forces every digit
and the stored string satisfies every test. Since $rc\le n+1+c$,
the number of binary clauses is $O(nf)$. Computing flags and choosing
the row and column costs $O(c+r+rfk^\eta L)$ variables and gates.
Using $rf\le (n+1)f/c+f$ gives the bound.
\end{proof}

\subsection{Assigning locations to the requested blocks}\label{sec:locations}

Assume $1\le s\le N$, since there is nothing to check for $s=0$.
Let $u:=2^{\lceil\eta L\rceil}$, and let $m$ be the least integer at
least two with $u^m\ge N$. Let $r$ be the least positive integer with
$u^r\ge s$. Then $r\le m=O(1)$.
Let $q$ be the least power of two at least $4um^2$, and let $d:=q/2$.
Since $q=\Theta(k^\eta)$, we have $q\le b$ for sufficiently large $k$.
For $q>b$ we can compare each position with all table entries and
test distinctness pairwise.

We use the expander of Guruswami, Umans, and Vadhan~\cite{GUV}
based on Parvaresh--Vardy codes~\cite{PV}. Label the $N$ blocks by
distinct polynomials $F$ of degree below $m$ over $\F_q$, which is
possible since $q^m\ge N$. Fix an irreducible polynomial $P_0$ of
degree $m$ over $\F_q$. For $0\le i<r$, let $F_i$ be the remainder
of $F^{u^i}$ modulo $P_0$. For each $\alpha\in\F_q$, block $F$ has
the location
\begin{equation}\label{eq:location}
 \bigl(\alpha,F_0(\alpha),\ldots,F_{r-1}(\alpha)\bigr)\in\F_q^{r+1}.
\end{equation}
The number of locations satisfies
\begin{equation}\label{eq:R}
 R:=q^{r+1}=q^2(q/u)^{r-1}u^{r-1}=O(sq^2),
\end{equation}
since $u^{r-1}\le s$ and $q/u=O(1)$.

In the notation of Guruswami, Umans, and Vadhan~\cite[Theorem~3.3]{GUV},
the parameters $n,h,m$ here are $m,u,r$, respectively.
Thus any $j\le s\le u^r$ distinct blocks have at least
$j(q-(m-1)(u-1)r)\ge dj$ distinct locations in total, since
$r\le m$ and $q\ge4um^2$. Thus Hall's theorem~\cite{Hall} applied to
$d$ copies of each requested block assigns $d$ locations to each
block without using any location twice.

In characteristic two, Shoup's algorithm~\cite[Theorems~3.2 and~4.1]{Shoup}
constructs a polynomial basis for $\F_q$ and the polynomial $P_0$ in
deterministic polynomial time. We can therefore compute all locations
in polynomial time. In this basis, addition and multiplication in
$\F_q$ use $O(L^2)$ gates per operation.

\subsection{Storing evaluations}

\begin{proof}[Proof of \cref{lem:table}]
Write a block as a fixed bit string of length $O(bL)$ and pad with
zeros to a multiple of $d\log_2 q$ bits. Divide the string into groups
of $d$ field elements of $\F_q$. For each group use the elements in
order as coefficients of a polynomial of degree below $d$.
We use the evaluation code of Reed and Solomon~\cite{RS}.
At the location of $F$ for $\alpha$ in \cref{eq:location}, store as a
single option the block index, $\alpha$, and the evaluations at $\alpha$
of all group polynomials for the block. We call this string a
\emph{fragment}. Since $\log_2 q=\Theta(L)$ and $d=q/2$, we may use
a common width $f=O(b/q)$ words including the index and point.
There are $Nq$ options in total, of combined width
$Nqf=O(Nb)=O(k^2)$.

At each location apply \cref{lem:rectangle} to choose one stored
fragment or the empty option. Reserve one bit in the stored strings
to distinguish fragments from the empty option.
For each valid proposed block require a
distinct in-range index and guess $d$ distinct points of $\F_q$ for
that block. Compute the predicted fragments from its proposed words
and the fixed zero padding. Require multiset equality between all
predicted fragments and the nonempty choices at the locations.
To compare fragments, use \cref{lem:sort} on records consisting of
index, point, word offset and value. Check distinctness of requested
index-point pairs and of nonempty output index-point pairs. Invalid
positions generate no requests.

For soundness, each predicted evaluation agrees with the stored
evaluation for that index and point. The $d$ distinct evaluations
determine each group polynomial and hence the proposed words.
For completeness, assign locations to the valid indices as in
\cref{sec:locations}.
The $d$ locations assigned to a given block use distinct points because
\cref{eq:location} gives only one location per point for that block.
Choosing exactly these fragments realizes the required multiset equality.

It remains to count variables, gates and clauses. For a location $y$,
let $n_y$ count its nonempty options. By \cref{eq:R} and
Cauchy--Schwarz,
\[
 \sum_y \sqrt{n_y f}\le\sqrt{R\cdot Nqf}
     =O(k^{5/3}q),\qquad
 Rf=O(sbq)=O(k^{5/3}q).
\]
Consequently \cref{lem:rectangle} uses $O(k^{5/3+2\eta}L)$ variables
and gates over all locations. The additional binary clauses number
$O(Nqf+Rf)=O(k^2)$. Evaluating each group by Horner's rule at the
$d$ proposed points uses $O(d^2)$ field operations, hence at most
$O(sbqL^2)$ gates over the $s$ positions. The scans, permutations
and comparisons cost $O((sdf+Rf+sb)L^2)$ gates, including inactive
positions. Since $2\eta<\eps$, all variables and gates fit in
$O_\eps(k^{5/3+\eps})$. All enumerations and circuits have polynomial
size and are constructed in polynomial time.
\end{proof}

\section{The kernel}\label{sec:proof}

We combine the three tables of \cref{sec:trees} into one array and
apply \cref{lem:table} once. In particular, the long descriptions of
damaged trees and the short descriptions of intact trees can share
the same mechanism for reading blocks.

\mainkernel*
\begin{proof}
It suffices to treat $0<\eps<1/3$, since a smaller positive exponent
slack gives the result for every larger one. Apply the preprocessing
of \cref{sec:reduce} and the rejection test of \cref{lem:pairs}.
On the continuing branch construct the three tables in \cref{sec:trees}.
Use distinct identifiers for records of different types, and retain
the underlying tree identifier in both types of tree record. Include the type, length and identifier in each record and
a bit indicating whether the tree is small in each tree record.
Use one tagged word per vertex, edge, attachment or pair, including
the multiplicity $\mu_e$ in the word for a pair $e$.
Since $2|E(T)|+d_T<b^2$ by \cref{sec:reduce}, a complete description
of $T$ takes $O(b^2)$ words.
A small-tree boundary or an interval takes $O(b)$ words.
Each boundary is stored at most twice and each pair occurs in just
one interval, so the total length is
$O(|V(H)|+|E(H)|+|P|+|\I|)=O(k^2)$ words.

Concatenate the records and cut the array into blocks of $b$ words.
Use a constant number of fields per word position to store the record
identifier, type, length and offset along with the data. Increasing
the word length by a constant factor accommodates these fields. Mark
padding at the end of the array invalid. Thus the table has
$N=O(k^2/b)=O(k^{5/3})$ blocks.
An interval of $w$ consecutive words meets at most $2+w/b$ blocks.
By the caps in \cref{sec:trees}, the selected records meet
$O(tb+a+(tb+2a))=O(k^{4/3})$ blocks in total.
More precisely, take the sum over the three record types of
the cap times $2+\lceil w_{\max}/b\rceil$, using the maximum
record length $w_{\max}$ of that type and zero contribution for an
empty table. Use this sum, capped at $N$, as $s$ in \cref{lem:table}.

Allow a use bit at each valid word in a returned block. Sort the used
words by record identifier and offset. In each group require offsets
starting at one and increasing by one up to the stored length.
Thus every used record is complete, and distinct block indices prevent
duplicates. Conversely, reading the union of blocks meeting a selection
and marking just the selected words realizes every selection within
the three caps. Check the caps by counting group starts. Check
disjointness of $\D$ and $\Pp$ by tree identifier and equality of the
selected interval identifiers with the open identifiers by
\cref{lem:sort}.

Choose the bits $x_v$ and $o_I$ and impose \cref{eq:open}.
Give each vertex entry of a used complete tree record one deletion bit,
with all unused deletion bits fixed to zero. Check that each such tree
has a positive deletion count, and check the total deletion bound in
\cref{sec:trees}. For every used edge, boundary entry and pair entry, obtain
the required endpoint bits by sorting requests together with the
deletion bits keyed by vertex. For $\D\cap\T$ and $\Pp$, group the
boundary entries at retained vertices of $A$ by tree and endpoint.
Count groups and groups of size at least two per tree to compute
$u_T$ and $v_T$. Sum the multiplicities of used pair entries with
retained endpoints and check \cref{eq:sum}. All summands and totals
are polynomial in $k$ and fit in words.

We realize $J$ from \cref{lem:certificate} as follows.
Give each vertex of $A$ a presence bit $1-x_v$ and each large tree
one vertex present exactly when its identifier is absent from $\D$.
Use \cref{lem:sort} to check these absence bits.
Place all edges of $H[A]$ directly between the corresponding vertices,
and for each large tree $T$ place the edges from $h_T$ to $A$ directly
according to $\partial T$. There are $O(k^2)$ direct edges in total.
For the used complete descriptions, create a vertex for each retained
tree vertex and edge records for exactly the internal and boundary edges
with both endpoints retained. For $\Pp$, create one vertex $h_T$ per
used record and an edge record per retained boundary entry. Implement
these choices by conditional vertices and validity bits on the available
positions. Use separate label ranges for vertices of $A$, vertices
inside damaged trees and contracted trees. Apply \cref{lem:sort} to
connect the edge records by their labels. Thus the acyclicity test
includes the direct edges and all selected records simultaneously.

Outside the circuit of \cref{lem:table}, the number of positions for
words, vertex and edge records, interval bits, vertices of $A$ and
representatives of large trees is
$O(sb+|\I|+a+|E(H)|/b)=O(k^{5/3})$.
Each position contributes a constant number of requests to each of a
constant number of sorts and scans. Thus the remaining checks and
connections cost $O(k^{5/3}L^2)$ vertices and edges by
\cref{lem:sort,lem:boolean}, apart from the direct edges and the
$|P|$ binary clauses in \cref{eq:open}.
Including \cref{lem:table}, the number of vertices is
$O_\eps(k^{5/3+\eps})$. The number of edges is
$O_\eps(k^2+k^{5/3+\eps})=O_\eps(k^2)$.

Output $(G',k'):=(Q,B)$ from \cref{lem:boolean} with multiplicities
capped at two. The disjoint pairs and triangles give $B\le |V(Q)|$.
By \cref{lem:table}, the permitted selections are exact.
By \cref{lem:sort,lem:boolean}, a solution in $Q$ of cost at most $B$
exists exactly when the constraints hold for some selection and $J$
is a forest. By \cref{lem:certificate} this is equivalent to a solution
of $(H,t)$. From any output solution read the surviving Boolean values,
recover $S$ and lift it as in \cref{sec:reduce}.
The preliminary budget check bounds $k$ by the number of input endpoints on the
continuing branch. Enumerating pairs within trees, building the tables
and constructing the constraints all take polynomial time in the input
length. The same holds for reconstruction.
\end{proof}

\end{document}